\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\CE}{CE}
\DeclareMathOperator{\girth}{girth}
\DeclareMathOperator{\diag}{diag}
\newcommand{\E}{\mathbb E}
\newcommand{\PG}{\mathcal P_G}

\title{Sharp asymptotics for Hadamard critical exponents\\ of graphs of large girth}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The Hadamard critical exponent of a graph is the threshold above which
entrywise powers preserve positive semidefiniteness for all nonnegative
positive semidefinite matrices supported on the graph. Let $M(D,g)$ be
the supremum of this exponent over finite simple graphs of maximum degree
at most $D$ and girth at least $g$. For $L=\log D$ and $c=\log 16$, we prove
\[
  2-M(D,g)=\frac{c}{L}
    +\frac{c(\log L+1-\log c)}{L^2}+o(L^{-2})
\]
whenever $D\to\infty$ and $g/\sqrt L\to\infty$ through finite thresholds.
For the upper bound on $M(D,g)$, we use the resolvent of a weighted
covering tree to scale the matrix and prove a uniform diagonal dominance
estimate. For the lower bound, we construct finite covers of a weighted
two-layer multigraph. A signing argument with prescribed cycle signs
raises the girth while preserving a lower bound on the spectrum.
\end{abstract}

\section{Introduction}

Entrywise powers preserve the zero pattern of a nonnegative matrix,
but they can destroy positive semidefiniteness. For matrices of order
$n\ge 3$ with no sparsity restriction, FitzGerald and Horn~\cite{FH}
showed that the positive powers preserving positive semidefiniteness
on all entrywise nonnegative positive semidefinite matrices are the
positive integers and the real numbers at least $n-2$.
Guillot, Khare, and Rajaratnam~\cite{GKR} introduced the graph critical
exponent to measure how this threshold depends on the allowed positions
of the nonzero entries.

For a finite simple graph $G$, let $\PG$ be the set of real symmetric
positive semidefinite matrices indexed by $V(G)$ with nonnegative
entries and with $A_{ij}=0$ whenever $i\ne j$ and $ij\notin E(G)$.
For $p>0$ write $A^{\circ p}=(A_{ij}^p)_{i,j\in V(G)}$, with $0^p=0$.
The Hadamard critical exponent of $G$ is
\[
 \CE(G)=\inf\bigl\{t>0 : A^{\circ p}\succeq 0
       \text{ for every } A\in\PG \text{ and every real } p\ge t\bigr\}.
\]
Write $\Delta(G)$ for the maximum degree and $\girth(G)$ for the length
of a shortest cycle, with $\girth(G)=+\infty$ for a forest. For finite
positive thresholds $D,g$, define
\[
 M(D,g)=\sup\bigl\{\CE(G):\Delta(G)\le D,\ \girth(G)\ge g\bigr\}.
\]

Bouthat and Guillot~\cite[Theorem~4.1]{BG} proved that the supremum of
$\CE(G)$ over connected triangle-free graphs with at least three vertices
is $2$. Their upper bound follows from a constraint on each row of a
matrix with unit diagonal. Their examples use two layers of vertices
whose contributions to a quadratic form have opposite signs.
We determine how closely the exponent can approach $2$ when the degree
is bounded and the girth grows. All logarithms are natural.

\begin{theorem}\label{thm:main}
Let $L=\log D$ and $c=\log 16$. Along every sequence of finite thresholds
$D,g$ such that $D\to\infty$ and $g/\sqrt L\to\infty$,
\begin{equation}\label{eq:main}
  2-M(D,g)=\frac{c}{L}
       +\frac{c(\log L+1-\log c)}{L^2}+o(L^{-2}).
\end{equation}
\end{theorem}

There is no upper restriction on the growth of $g$. In fact, the
examples giving the lower bound on $M(D,g)$ work for every finite
girth requirement at each sufficiently large $D$. Only the number of
vertices in the construction needs to grow with that requirement.

\subsection{Proof strategy}

Fix a sequence as in Theorem~\ref{thm:main} and a constant $\eta>0$. Put
\begin{equation}\label{eq:apm}
 a_\pm=\frac{c}{L}+\frac{c(\log L+1-\log c)\pm\eta}{L^2}.
\end{equation}
We will prove that eventually
\begin{equation}\label{eq:sandwich}
 2-a_+\le M(D,g)\le 2-a_-.
\end{equation}

The upper bound requires preservation for a whole interval of powers.
Section~\ref{sec:scaling} passes from the finite matrix to the universal
cover of its support. A localization argument on the tree loses a factor
$1+O(g^{-2})$ on the lighter edges and leaves the heaviest edges unchanged.
The resolvent then gives a diagonal scaling $H$ with diagonal entries
$h_i$ and an edge parameter $z_{ij}$ for each nonzero off-diagonal entry.
In the absence of the localization loss, the relations are
\[
  \sum_{j\sim i} z_{ij}=h_i-1,\qquad H_{ij}^2=z_{ij}(1+z_{ij})
  \quad (j\sim i).
\]
These identities explain the leading constant. If a row has bounded
diagonal $h$ and distributes $h-1$ evenly over $D$ edges, then at
$p=2-a$ with $aL\to A_0$ the sum of the powered off-diagonal entries
tends to $e^{A_0/2}(h-1)$ for fixed $h>1$. The diagonal tends to $h^2$.
The minimum of $h^2/(h-1)$ is $4$, attained at $h=2$, giving
$A_0=2\log 4=c$.

To resolve the next term we subtract a small positive multiple of $H$
from $H^{\circ p}$ before testing diagonal dominance. Section~\ref{sec:rows}
shows that every possible failure of the resulting row inequality must
have $h\to 2$ and $aL\to c$. In this regime two scalar estimates control
the entries on opposite sides of the sign change in $H_{ij}^p-\lambda H_{ij}$.

For the converse, Section~\ref{sec:covers} develops a weighted version of
the signing argument of Marcus, Spielman, and Srivastava~\cite{MSS}.
Prescribing signs on disjoint cycles lets us remove shortest cycles
in successive two-sheeted covers while retaining a spectral lower bound.
Section~\ref{sec:layers} applies this construction to a multigraph with
two edge weights. The vector taking opposite signs on the two layers
detects a negative eigenvalue after powering at $p=2-a_+$.

\section{Localization and diagonal scaling}\label{sec:scaling}

Take an admissible graph $G$ and $A\in\PG$. A zero diagonal entry
forces its row and column to vanish by the principal minors of order two.
We may discard these rows and columns, and the all-zero case is immediate.
For each positive diagonal matrix $E$,
\begin{equation}\label{eq:congruence}
 (EAE)^{\circ p}=E^p A^{\circ p}E^p.
\end{equation}
We may therefore assume that $A=I+W$, where $W$ has zero diagonal.
Use $i\sim j$ to denote an edge of the support graph, defined by $W_{ij}>0$.
This graph inherits both the degree and girth bounds.

Eventually $g>3$, so the neighbors of $i$ form an independent set.
The principal block of $A$ on these neighbors is the identity.
Taking its Schur complement in the block on $i$ and its neighbors gives
the triangle-free estimate of Bouthat and Guillot~\cite[Lemma~4.4]{BG},
\begin{equation}\label{eq:squares}
 \sum_{j\sim i} W_{ij}^2\le 1.
\end{equation}
In particular $W_{ij}\le 1$. For $p\ge 2$ each off-diagonal row sum of
$A^{\circ p}$ is at most one. A real symmetric diagonally dominant
matrix with nonnegative diagonal is positive semidefinite, as follows
by applying $2|uv|\le u^2+v^2$ to each off-diagonal term of its quadratic
form. This settles all $p\ge 2$.

Call an edge \emph{heavy} if $W_{ij}>4/5$ and \emph{light} otherwise.
The heavy edges form a matching by~\eqref{eq:squares}. Define
\[
 R=\lfloor g/8\rfloor,\qquad
 \rho=\cos\frac{\pi}{R+1},\qquad \alpha=\rho^{-1}.
\]
We take $D$ large enough that $R\ge 2$. Our assumption on $g$ gives
\begin{equation}\label{eq:loss}
 \log\alpha=O(g^{-2})=o(L^{-1}).
\end{equation}

\begin{lemma}\label{lem:local}
On the universal covering tree of any component of the support graph,
lift the edge weights of $W$ and multiply the light weights by $\rho$,
leaving the heavy weights unchanged. The resulting adjacency operator
$B$ has norm at most one on $\ell^2$ of the tree.
\end{lemma}

\begin{proof}
Root the covering tree at a lift of a vertex $i$. Its vertices are the
walks from $i$ that never immediately reverse an edge, including the
empty walk. Each walk is adjacent to its one-step extensions, and the
projection to the endpoint maps each neighborhood bijectively to the
neighborhood of its image. Unique path lifting gives the same description
upon rerooting at any vertex of the tree. The lifted adjacency $T$ before
modification and the operator $B$ are bounded and self-adjoint since the
degrees and weights are bounded.

Contract the lifted heavy matching and root the contracted tree.
Let $n(v)$ be the depth of the image of $v$ after contraction.
Heavy edges have endpoints of equal depth, and light edges join
consecutive depths. Consider the subgraph induced by any $R$ consecutive
depths. Within each component the contracted distance between two
vertices is at most $2(R-1)$, since their least common ancestor lies in
the same depth interval. A path of contracted length $m$ uses at most
$m+1$ heavy edges in the original tree. Thus each component before
contraction has diameter at most $4R-3$.

Projection maps each such component isomorphically onto an induced
subgraph of the support graph. Indeed, a path joining distinct vertices
with the same image would project to a closed walk of length at most
$4R-3$ without an immediate reversal in its interior. A shortest segment
between repeated vertices would give a cycle of length less than $g$.
Once injectivity is known, any extra edge between projected vertices
would close a cycle of length at most $4R-2<g$. It follows by restriction
from $A$ that the compression of $I+T$ to each component is positive
semidefinite. Changing signs on one side of the tree bipartition gives
the same conclusion for $I-T$.

Let $f(j)$ be proportional to $\sin(\pi j/(R+1))$ on $1\le j\le R$
and zero elsewhere, with $\sum_{j\in\mathbb Z}f(j)^2=1$. Then
\[
  \sum_{j\in\mathbb Z} f(j)f(j+1)=\rho,
\]
by multiplying $f(j-1)+f(j+1)=2\rho f(j)$ by $f(j)$ and summing over
$1\le j\le R$. For a finitely supported real vector $u$, put
$u^{(b)}_v=u_v f(n(v)-b)$ for $b\in\mathbb Z$. The component inequalities
apply to $u^{(b)}$ for both signs. Summing them gives
\[
 0\le \sum_{b\in\mathbb Z}
 \langle u^{(b)},(I\pm T)u^{(b)}\rangle
 =\langle u,(I\pm B)u\rangle .
\]
Indeed, the diagonal and heavy edges acquire a factor of one and light
edges acquire a factor of $\rho$. Density gives the assertion.
\end{proof}

\begin{lemma}\label{lem:scale}
For $0<r<1$ there are numbers $h_i\ge 1$ and symmetric parameters
$z_{ij}>0$ on the support edges such that, writing
\[
 E_r=\diag(\sqrt{h_i}),\qquad H=E_r(I+rW)E_r,\qquad w_{ij}=H_{ij}
 \quad(i\sim j),
\]
we have $H\succeq 0$ and
\begin{equation}\label{eq:scale}
 h_i=1+\sum_{j\sim i}z_{ij},\qquad
 w_{ij}=\beta_{ij}\sqrt{z_{ij}(1+z_{ij})}.
\end{equation}
Here $\beta_{ij}=1$ on heavy edges and $\beta_{ij}=\alpha$ on light edges.
The ratio $w_{ij}/\sqrt{h_i h_j}$ is at most one on heavy edges and at
most $4/5$ on light edges.
\end{lemma}

\begin{proof}
On each covering tree, Lemma~\ref{lem:local} gives the norm-convergent
series
\[
 K=(I-rB)^{-1}=\sum_{m\ge 0}(rB)^m.
\]
Its entries are nonnegative. Put $h_i=K_{uu}$ for any lift $u$ of $i$.
For a lifted edge $uv$ over $ij$ put $b=rB_{uv}$ and $z_{ij}=bK_{uv}$.
Rerooting the tree at any other lift of $i$ identifies the rooted
weighted trees, including the unique edge at the root above $ij$.
Thus the definitions are independent of the lifts. We have $h_i\ge 1$
and $K_{uv}\ge b>0$. The diagonal of $(I-rB)K=I$ gives the first
identity in~\eqref{eq:scale}.

Eliminate the complement of $\{u,v\}$ in $I-rB$. The compression to
that complement is bounded below by $(1-r)I$ and hence invertible.
Each component of the complement touches at most one of $u,v$, so the
off-diagonal entry of the Schur complement remains $-b$. By block
inversion the Schur complement is the inverse of the principal block
of $K$ on $u,v$. Consequently
\[
 b=\frac{K_{uv}}{h_i h_j-K_{uv}^2},\qquad
 b^2 h_i h_j=z_{ij}(1+z_{ij}).
\]
Since $w_{ij}/\sqrt{h_i h_j}=rW_{ij}=\beta_{ij}b$, this proves the second
identity and the ratio bounds. Finally $I+rW=(1-r)I+rA\succeq 0$.
\end{proof}

\section{A uniform row inequality}\label{sec:rows}

For $0\le a\le a_-$ put $p=2-a$ and set
\begin{equation}\label{eq:params}
 \lambda=8\sqrt{\frac{c}{DL}},\qquad
 \delta=\frac{2\log\alpha}{\log(5/4)},\qquad q=p-2\delta.
\end{equation}
By~\eqref{eq:loss}, $\delta=o(1/L)$ and $q\to 2$ uniformly in $a$.
The factor $(h_i/h_j)^\delta$ below compensates for the factor $\alpha$
in~\eqref{eq:scale} even when the resolvent diagonals are unbounded.

\begin{lemma}\label{lem:rows}
For all sufficiently large $D$ along the given sequence, every matrix
in Lemma~\ref{lem:scale} satisfies
\begin{equation}\label{eq:row}
 \sum_{j\sim i}|w_{ij}^p-\lambda w_{ij}|
                \left(\frac{h_i}{h_j}\right)^\delta
 \le h_i^p-\lambda h_i
\end{equation}
at every vertex $i$, uniformly in $0<r<1$ and $0\le a\le a_-$.
\end{lemma}

\begin{proof}
Suppose there is a sequence of violating rows with $D\to\infty$.
In each row write $h=h_i$, $s=h-1=\sum_{j\sim i}z_{ij}$, and abbreviate
$z_{ij},w_{ij},\beta_{ij}$ by $z,w,\beta$ in individual summands.
After passing to a subsequence, $aL\to A_0\in[0,c]$, and either
$h\to\infty$ or $h\to H_0<\infty$.

\medskip
\noindent\textit{Unbounded diagonals.}
Suppose first that $h\to\infty$. Define $F(z)=[z(1+z)]^{q/2}$.
The key estimate from~\eqref{eq:scale} is
\begin{equation}\label{eq:compensate}
 \frac{w^p}{h^{2\delta}}\left(\frac{h}{h_j}\right)^\delta
 = F(z)\beta^q\left(\frac{w}{\sqrt{hh_j}}\right)^{2\delta}
 \le \beta^{-2}F(z).
\end{equation}
For a heavy edge this uses $\beta=1$. For a light edge,
$\alpha^q(4/5)^{2\delta}=\alpha^{q-4}\le\alpha^{-2}$.

Divide~\eqref{eq:row} by $h^{2\delta}$ and write
$m=\lambda h^{1-p}\le\lambda<1/2$. The new right side is $(1-m)h^q$.
If $w^p\ge\lambda w$, then $z\le h-1$ gives $w\le\beta h$, whence
\[
 \beta^{-2}(1-\lambda w^{1-p})
 \le \beta^{-2}(1-m\beta^{1-p})\le 1-m.
\]
For the last inequality, $1<p\le 2$ and $\beta\ge 1$ imply
\[
 m(1-\beta^{1-p})\le m(\beta-1)\le (1-m)(\beta^2-1).
\]
Thus~\eqref{eq:compensate} bounds this divided summand by $(1-m)F(z)$.
If $w^p<\lambda w$, then $w<1$ and $z<1$. The divided summand is
at most $\lambda w$ since $(hh_j)^{-\delta}\le 1$. For these edges
$w\le\alpha\sqrt{2z}$, so their total contribution is at most
\[
 \lambda\alpha\sqrt{2Ds}=O\bigl(\sqrt{h/L}\bigr)
\]
by Cauchy--Schwarz.

We claim that $\sum_{j\sim i}F(z_{ij})\le F(s)+O(1)$. For $z\ge 1$,
$F(z)/z$ is eventually increasing, since its logarithmic derivative
has the sign of $(q/2-1)+(q-1)z$. For $D^{-1}\le z<1$,
\[
 \frac{F(z)}{z}\le 2D^{1-q/2}=O(1),
 \qquad
 \frac{F(s)}{s}\ge s^{q-1}\longrightarrow\infty.
\]
Here $(1-q/2)L=aL/2+\delta L=O(1)$. It follows that
$F(z)\le zF(s)/s$ for all $z\ge D^{-1}$ in the row. The remaining
edges contribute at most $2D^{1-q/2}=O(1)$ in total, proving the claim.
By concavity of $t^{q/2}$ at $t=1$,
\[
 F(s)=h^q(1-1/h)^{q/2}\le h^q-\frac q2 h^{q-1}.
\]
The divided left side of~\eqref{eq:row} is therefore at most
\[
 (1-m)\left(h^q-\frac q2 h^{q-1}\right)+O(1)+O\bigl(\sqrt{h/L}\bigr).
\]
Both errors are $o(h^{q-1})$ since $q\to 2$. This contradicts the
assumed violation without imposing any upper bound on the growth of $h$.

\medskip
\noindent\textit{Bounded diagonals.}
Now suppose $h\to H_0<\infty$. The row factors are at most
$h^\delta=1+o(L^{-1})$. Since $1+z\le h$,
\[
 \lambda\sum_{j\sim i} w_{ij}
 \le\lambda\alpha\sqrt{Dhs}=O(L^{-1/2}).
\]
To find the possible limiting values of $h$ and $aL$, split the edges
at $z=1/(DL^2)$ and $z=L^{-2}$. Below the first cutoff the sum of
$w^p$ is $O(D(DL^2)^{-p/2})=o(1)$. Between the cutoffs,
\[
 \frac{w^p}{z}=\beta^p z^{-a/2}(1+z)^{p/2}
 \le\alpha^p(DL^2)^{a/2}(1+L^{-2})=e^{A_0/2}+o(1).
\]
Above the second cutoff, $z^{-a/2}\le L^a=1+o(1)$, giving
$w^p/z\le h+o(1)$. By the triangle inequality and $\sum z=s$,
violation of~\eqref{eq:row} implies
\[
 H_0^2\le (H_0-1)\max\{e^{A_0/2},H_0\}.
\]
We have $H_0(H_0-1)<H_0^2$, $e^{A_0/2}\le 4$, and
$H_0^2-4(H_0-1)=(H_0-2)^2$. Hence necessarily
\begin{equation}\label{eq:critical}
 h\longrightarrow 2,\qquad aL\longrightarrow c.
\end{equation}

\medskip
\noindent\textit{The scalar estimates near equality.}
To derive the factor $8$ in~\eqref{eq:params}, put
$\lambda_u=u\sqrt{c/(DL)}$ for a fixed $u>0$, so $\lambda=\lambda_8$.
Write $a_*=a_-$ and define
\begin{equation}\label{eq:b}
 b_u=\max_{t>0}\{t^{-a_*}-\lambda_u/t\}
     =(1-a_*)\left(\frac{a_*}{\lambda_u}\right)^{a_* /(1-a_*)}.
\end{equation}
The derivative changes from positive to negative at
$t=(\lambda_u/a_*)^{1/(1-a_*)}$. We first compute $b_u$ to order $L^{-1}$.
With $B_-=c(\log L+1-\log c)-\eta$ we have
\begin{align*}
 \log(a_*/\lambda_u)
   &=\tfrac12 L-\tfrac12\log L+\tfrac12\log c-\log u+o(1),\\
 \frac{a_*}{1-a_*}
   &=\frac cL+\frac{B_-+c^2}{L^2}+o(L^{-2}).
\end{align*}
Using $\log(1-a_*)=-c/L+o(L^{-1})$ in~\eqref{eq:b} gives
\begin{align*}
 \log b_u
 &=\frac c2+\frac{-c+(B_-+c^2)/2}{L}\\
 &\qquad+\frac{c}{L}\left(-\tfrac12\log L+\tfrac12\log c-\log u\right)
    +o(L^{-1})\\
 &=\frac c2+\frac{-c/2+c\log(4/u)-\eta/2}{L}+o(L^{-1}),
\end{align*}
where $c/2=\log 4$. Thus
\begin{equation}\label{eq:bexp}
 b_u=4+\frac{-2c+4c\log(4/u)-2\eta}{L}+o(L^{-1}).
\end{equation}

Consider first $z>L^{-2}$. By~\eqref{eq:critical} and the preceding
large-edge estimate, $w^p/z\le 2+o(1)$, while
$\lambda_u w/z=O(\lambda_u L)=o(1)$. Hence
$|w^p-\lambda_u w|\le b_u z$ for all these edges.
For $z\le L^{-2}$ we have $w<1$ and $w^2\le\alpha^2(1+L^{-2})z$.
Since $a\le a_*$,
\[
 w^p-\lambda_u w\le w^2(w^{-a_*}-\lambda_u/w)\le b_u w^2.
\]
For the opposite sign we need only consider $w^{p-1}<\lambda_u$.
Then $w\le\lambda_u$ and $w^{-a}\ge\lambda_u^{-a}=4+o(1)$
by~\eqref{eq:critical}. Completing the square yields
\begin{align}
 \lambda_u w-w^p-b_u w^2
 &\le \lambda_u w-(b_u+\lambda_u^{-a})w^2 \notag\\
 &\le \frac{\lambda_u^2}{4(b_u+\lambda_u^{-a})}
   =\frac{cu^2/32+o(1)}{DL}.\label{eq:square}
\end{align}
Summing over at most $D$ edges and using~\eqref{eq:loss} gives
\begin{align*}
 \sum_{j\sim i}|w_{ij}^p-\lambda_u w_{ij}|
            \left(\frac{h}{h_j}\right)^\delta
 &\le h^\delta\left[b_u\alpha^2(1+L^{-2})s
                   +\frac{cu^2/32+o(1)}{L}\right]\\
 &=b_u s+\frac{cu^2}{32L}+o(L^{-1}).
\end{align*}
By~\eqref{eq:bexp} and $s\to 1$, the terms of order $L^{-1}$ that
depend on $u$ have combined coefficient $4c\log(4/u)+cu^2/32$.
Its derivative is
$-4c/u+cu/16$, so the minimum occurs at $u=8$. In particular,
\[
 b_8=4+\frac{-2c-4c\log 2-2\eta}{L}+o(L^{-1}),
 \qquad \frac{c\cdot 8^2}{32}=2c.
\]
On the diagonal, Taylor expansion using~\eqref{eq:critical} gives
\[
 h^p-\lambda h=h^2-\frac{4c\log 2}{L}+o(L^{-1}).
\]
Consequently the right side of~\eqref{eq:row} minus its left side
is at least
\[
 h^2-4(h-1)+\frac{2\eta}{L}+o(L^{-1})
 =(h-2)^2+\frac{2\eta}{L}+o(L^{-1})>0
\]
eventually. This excludes the last possible sequence of violations.
\end{proof}

\begin{proposition}\label{prop:upper}
For all sufficiently large $D$ along the given sequence,
$M(D,g)\le 2-a_-$.
\end{proposition}

\begin{proof}
Let $2-a_-\le p\le 2$ and $P=\diag(h_i^{-\delta})$.
Apply Lemma~\ref{lem:rows} to the scaling from Lemma~\ref{lem:scale}.
Multiplying~\eqref{eq:row} by $h_i^{-2\delta}$ shows
that $P(H^{\circ p}-\lambda H)P$ is diagonally dominant with
nonnegative diagonal. Hence $H^{\circ p}\succeq\lambda H\succeq 0$.
Undoing the scaling by~\eqref{eq:congruence} gives
$(I+rW)^{\circ p}\succeq 0$ for every $0<r<1$. Letting $r\uparrow 1$
preserves the inequality by continuity of each finite quadratic form.
Together with~\eqref{eq:squares} for $p\ge 2$ and the initial diagonal
normalization, this proves the proposition.
\end{proof}

\section{Finite covers with a spectral lower bound}\label{sec:covers}

In this section graphs are finite loopless multigraphs, and two distinct
parallel edges form a cycle of length two. Give each edge $e$ a weight
$u_e>0$. Let $U$ be the adjacency matrix with entry $U_{ij}$ equal to
the sum of the weights of edges joining $i$ and $j$. For a signing
$\sigma\in\{-1,1\}^{E}$, define $U_\sigma$ by replacing each $u_e$
in this sum by $\sigma_e u_e$.

A two-sheeted cover introduces the eigenvalues of $U_\sigma$ in addition
to those of $U$. To increase the girth we need control of the new
eigenvalues even after fixing the signs on certain cycles. We adapt the
polynomial method of Marcus, Spielman, and Srivastava~\cite[Sections~5 and~6]{MSS}
and give the details for these constraints.

\begin{lemma}[Signing with prescribed cycles]\label{lem:signing}
Suppose that
\begin{equation}\label{eq:budget}
 u_e\le b_0\le \tfrac12,\qquad
 \sum_{e\ni v} u_e^2\le S\ \text{ for every }v,\qquad
 2S+4b_0^2<\tfrac12 .
\end{equation}
Prescribe arbitrary signs on the edges of a family of vertex-disjoint
cycles. The prescription extends to a signing $\sigma$ for which
$I+U_\sigma$ is positive definite.
\end{lemma}

\begin{proof}
We may assume that the graph has at least one vertex.

\medskip
\noindent\textit{Real-rootedness.}
First let the signs be independent with arbitrary probabilities,
including zero and one. We show that
\[
 P(t)=\E\det(tI+U_\sigma)
\]
has only real roots. For each edge $e=ij$, choose an ordering of its
endpoints and put
\[
 v_e=\sqrt{u_e}(\mathbf e_i-\sigma_e\mathbf e_j),
 \qquad Q_e=\E(v_e v_e^{\mathsf T}),
\]
where $\mathbf e_i$ denotes a coordinate vector. Let $J$ be diagonal
with $J_{ii}=\sum_{e\ni i}u_e$. Then $Q_e\succeq 0$ and
$U_\sigma=J-\sum_e v_e v_e^{\mathsf T}$. We claim that
\begin{equation}\label{eq:mixed}
 P(t)=\left.
 \left(\prod_e(1-\partial_{z_e})\right)
 \det\left(tI+J+\sum_e z_e Q_e\right)
 \right|_{z=0}.
\end{equation}
With fixed rank-one matrices $v_e v_e^{\mathsf T}$ in place of $Q_e$,
the determinant is affine in each $z_e$ separately, since two columns
from the same rank-one term are dependent. The operation on the right
then evaluates the determinant at $z_e=-1$ for every $e$. For general
matrices only square-free monomials contribute to the right side.
By column expansion, each such coefficient is multilinear in the
matrices indexed by its monomial. Independence thus gives~\eqref{eq:mixed}
upon taking expectations.

When $t$ and all $z_e$ have positive imaginary parts, the matrix in
the determinant in~\eqref{eq:mixed} has positive definite imaginary
part, so its determinant is nonzero. Each operation $1-\partial_{z_e}$
preserves this nonvanishing property. Indeed, fix all other arguments in
the open upper half-plane and denote the resulting polynomial in $z_e$
by $f$. If $f$ is nonconstant, all its roots $\xi$ lie in the closed
lower half-plane, and
\[
 \frac{f'(z_e)}{f(z_e)}=\sum_\xi \frac{1}{z_e-\xi}
\]
has strictly negative imaginary part for $\operatorname{Im} z_e>0$.
In particular it cannot equal one. Nonzero constants are unchanged.

After applying all the operators, set every $z_e=\mathrm{i}\epsilon$
and let $\epsilon\downarrow 0$. The polynomials in $t$ are monic of fixed
degree, and their coefficients converge. Their root multisets therefore
converge to that of $P$. Indeed, the roots are bounded by one plus the
maximum modulus of a nonleading coefficient, and any convergent subsequence
of the lists of roots gives a factorization of the limit. All roots of
$P$ consequently lie in the closed lower half-plane. Since $P$ has real
coefficients, they are real.

\medskip
\noindent\textit{Choosing signs.}
Keep the prescribed signs fixed and make the other signs independent
and fair. Expose one free sign at a time. If $P_0,P_1$ are the two
conditional expected polynomials at a step, then every mixture
$(1-s)P_0+sP_1$ for $0\le s\le 1$ is real-rooted by the preceding
argument with a biased sign. Write $\mu(s)$ for its largest root.
If both $\mu(0)$ and $\mu(1)$ exceeded $\mu(1/2)$, choose $t$ strictly
between $\mu(1/2)$ and $\min\{\mu(0),\mu(1)\}$. By continuity, $\mu(s)$
would equal $t$ at a point on each side of $1/2$. Yet evaluation of
the mixture at $t$ is affine in $s$ and nonzero at $1/2$. Thus we can
choose the sign without increasing the largest root. Iterating gives
a completion whose largest root is at most that of $P$ for the original
fair choices.

\medskip
\noindent\textit{Bounding the largest root.}
We show that this initial $P(t)$ is positive for every $t\ge 1$.
Fix such a $t$, and let $P_X$ denote the expected determinant of the
principal submatrix of $tI+U_\sigma$ on a vertex subset $X$, with
$P_\varnothing=1$. Expanding according to the permutation cycle
containing $v\in X$ gives
\begin{equation}\label{eq:rec}
 P_X=tP_{X\setminus\{v\}}
 -\sum_{\substack{e=vj\\ j\in X}}u_e^2 P_{X\setminus\{v,j\}}+E_X(v).
\end{equation}
Here $E_X(v)=0$ unless a prescribed cycle $C$ through $v$ lies in $X$,
in which case
\begin{equation}\label{eq:cycle}
 E_X(v)=2(-1)^{|C|-1}
 \left(\prod_{e\in C}\sigma_e u_e\right)P_{X\setminus V(C)}.
\end{equation}
To verify the formula, a transposition contributes the negative square
of the sum of signed parallel weights. The individual squares give
the sum in~\eqref{eq:rec}. The only mixed terms surviving expectation
come from two prescribed parallel edges, giving~\eqref{eq:cycle} for
$|C|=2$. In a longer permutation cycle each selected edge occurs once,
so a single fair sign makes its expectation zero. A cycle using only
prescribed edges must traverse the unique prescribed cycle through $v$
in one of its two orientations. In every case the remaining permutation
uses disjoint vertices and hence independent edge variables.

Induct on $|X|$ to prove positivity and
$P_X/P_{X\setminus\{v\}}>1/2$ for every $v\in X$, starting with
$P_\varnothing=1$. After division by $P_{X\setminus\{v\}}$, each
additional vertex deletion in a numerator costs at most a factor of two
by induction. The edge sum thus costs at most $2S$. For a prescribed
cycle of length $\ell\ge 2$ the absolute value of the divided cycle term
is at most
\[
 2b_0^\ell 2^{\ell-1}=(2b_0)^\ell\le 4b_0^2.
\]
It follows from~\eqref{eq:budget} that
\[
 \frac{P_X}{P_{X\setminus\{v\}}}\ge t-2S-4b_0^2>\tfrac12,
\]
which completes the induction. In particular $P$ has largest root less
than one. The selected completion has the same strict bound, and the
largest root of $\det(tI+U_\sigma)$ is $-\lambda_{\min}(U_\sigma)$.
\end{proof}

A cover maps vertices and edges onto those of the base graph, preserving
incidence and inducing a bijection on incident edges at each vertex.
Each edge in the cover inherits the weight of its image.

\begin{lemma}\label{lem:cover}
If~\eqref{eq:budget} holds and $I+U\succeq 0$, then for every finite $g$
there is a finite simple cover of girth at least $g$ whose weighted
adjacency $U'$ satisfies $I+U'\succeq 0$.
\end{lemma}

\begin{proof}
For a signing $\sigma$, take vertices $(v,\tau)$ with $\tau\in\{1,-1\}$
and, for each edge $e=ij$ and each $\tau$, join $(i,\tau)$ to
$(j,\tau\sigma_e)$. The adjacency of this two-sheeted cover acts as
$U$ on functions constant on each fiber and as $U_\sigma$ on functions
of the form $(v,\tau)\mapsto \tau f(v)$. These subspaces are orthogonal
and span the whole space. A signing from Lemma~\ref{lem:signing} thus
preserves the lower spectral bound $-1$. The local bijection preserves
the bounds in~\eqref{eq:budget}.

Suppose that the current girth is $\ell<\max\{3,\lceil g\rceil\}$.
Keep this graph as the base for one stage of the construction. In any
successive cover a cycle projects to a closed walk without immediate
edge reversals, including at the join, by local bijectivity. A shortest
segment between repeated vertices is a cycle, allowing two distinct
parallel edges. Its length is at least $\ell$. Thus no shorter cycle
can occur, and every cycle of length $\ell$ in the cover projects
bijectively to a base cycle of length $\ell$.

List all the base cycles of length $\ell$ and process them in turn.
For each such cycle, its full edge preimage in the current cover is a
union of vertex-disjoint cycles, since every vertex over it has degree
two in that preimage. On each component of length $\ell$ prescribe
signs with product $-1$. If there are any such components, extend the
signing by Lemma~\ref{lem:signing} and take the two-sheeted cover.
One traversal of each prescribed cycle changes the sheet, so none of
these cycles has a lift of length $\ell$. A cycle of length $\ell$
over the same base cycle cannot reappear in a later cover, since it
would project to one in this intermediate cover.

After the finite list is exhausted, the girth has increased by at least
one. Finitely many stages suffice, stopping also if the graph becomes
acyclic. The absence of cycles of length two ensures simplicity.
\end{proof}

\section{Two weighted layers and the lower bound}\label{sec:layers}

The two scalar bounds in Section~\ref{sec:rows} suggest the edge weights
for the construction. At $u=8$ the maximizer in~\eqref{eq:b} is
asymptotic to $2\sqrt{L/(cD)}$, since $a_*L\to c$ and
$\log(\lambda/a_*)\sim -L/2$. The quadratic in~\eqref{eq:square} is
maximized at a weight asymptotic to $\lambda/16=\tfrac12\sqrt{c/(DL)}$.
Their ratio, smaller to larger, is asymptotic to $c/(4L)$. We use this
ratio for the two weights in the layer construction and balance the
total incident weight of each type. The test on the difference of the
layers follows Bouthat and Guillot~\cite[Proposition~4.3]{BG}.

\begin{proposition}\label{prop:lower}
For every fixed $\eta>0$ and all sufficiently large $D$, for every
finite $g$ there exist a finite simple graph $G$ with $\Delta(G)\le D$
and $\girth(G)\ge g$ and a matrix $A\in\PG$ such that $A^{\circ(2-a_+)}$
has a negative eigenvalue. In particular $M(D,g)\ge 2-a_+$.
\end{proposition}

\begin{proof}
Choose the integers
\begin{align*}
 m&=\lfloor D^{2/3}\rfloor,\qquad
 k=m\left\lfloor\frac{cD}{4Lm}\right\rfloor,\\
 d&=(m-1)\left\lfloor\frac{D-k}{m-1}\right\rfloor,\qquad N=d+k.
\end{align*}
The rounding gives $D-m<N\le D$ and $k=cD/(4L)+O(m)$.
Since $m=o(D/L)$, eventually $d>k>0$ and
\begin{equation}\label{eq:theta}
 \theta=\frac{k}{N}=\frac{c}{4L}+o(L^{-1}).
\end{equation}
Set
\begin{equation}\label{eq:weights}
 \gamma=1-L^{-2},\qquad
 x=\gamma\sqrt{\frac{d}{4kN}},\qquad
 y=\frac{kx}{d}.
\end{equation}

Take two layers of $m$ vertices each. Between every two vertices in
different layers put $k/m$ parallel edges of weight $x$. Between every
two distinct vertices in the same layer put $d/(m-1)$ parallel edges
of weight $y$. Each vertex has $k$ edges across layers and $d$ within
its layer, counted with multiplicity. On vectors constant on each
layer the adjacency $U$ acts by
\[
 \begin{pmatrix}dy&kx\\ kx&dy\end{pmatrix},
\]
with eigenvalues $0$ and $2kx$ because $dy=kx$. On the orthogonal
complement the two layer sums vanish, so the cross terms vanish and
the within-layer terms act by $-dy/(m-1)$. Since
$kx=O(\sqrt{D/L})$ and $m\sim D^{2/3}$, this last eigenvalue tends
to zero. Hence $I+U\succeq 0$ for large $D$.

The sum of the squares of the individual edge weights at each vertex is
\[
 S=kx^2+dy^2=\frac{\gamma^2}{4}.
\]
The largest edge weight is $b_0=x=O(\sqrt{L/D})$. Thus
\[
 4b_0^2=o(L^{-2}),\qquad
 \frac12-2S=\frac{1}{L^2}-\frac{1}{2L^4},
\]
so~\eqref{eq:budget} holds. Apply Lemma~\ref{lem:cover} to obtain a
finite simple graph $G$ of girth at least $g$ with $A=I+U'\in\PG$.
The two layers pull back to a partition of the cover. Each vertex still
has $k$ incident edges of weight $x$ across layers and $d$ of weight $y$
within its layer. In particular $\Delta(G)=N\le D$.

We take entrywise powers only now, when each edge contributes to a
distinct pair of entries. Put $a=a_+$ and $p=2-a$. The vector equal
to one on the first layer and minus one on the second is an eigenvector
of $A^{\circ p}$ with eigenvalue $1+dy^p-kx^p$. By~\eqref{eq:weights},
\begin{equation}\label{eq:test}
 kx^p-dy^p=\frac{\gamma^2}{4}
 \bigl[(1-\theta)x^{-a}-\theta y^{-a}\bigr].
\end{equation}
Since $\log N=L+o(1)$, equation~\eqref{eq:theta} gives
\begin{align*}
 -2\log x
 &=\log N+\log\frac{4\theta}{1-\theta}-2\log\gamma\\
 &=L-\log L+\log c+o(1).
\end{align*}
Multiplication by $a_+/2$ cancels the terms of order $(\log L)/L$,
leaving
\begin{align*}
 -a\log x
 &=\frac c2+
 \frac{c(-\log L+\log c)+c(\log L+1-\log c)+\eta}{2L}
 +o(L^{-1})\\
 &=\frac c2+\frac{c+\eta}{2L}+o(L^{-1}),
\end{align*}
where $(\log L)^2/L^2=o(L^{-1})$. Also $y=x\theta/(1-\theta)$, so
$-a\log y=-a\log x+O(a\log L)=c/2+o(1)$. Consequently
\[
 x^{-a}=4\left(1+\frac{c+\eta}{2L}+o(L^{-1})\right),
 \qquad y^{-a}=4(1+o(1)).
\]
Substituting in~\eqref{eq:test} and using $\gamma^2=1+O(L^{-2})$ yields
\begin{align*}
 kx^p-dy^p
 &=\gamma^2\left[1+\frac{c+\eta}{2L}-2\theta+o(L^{-1})\right]\\
 &=1+\frac{\eta}{2L}+o(L^{-1})>1
\end{align*}
for all sufficiently large $D$. The resulting negative eigenvalue
excludes every threshold $t\le 2-a_+$ in the definition of $\CE(G)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:upper} and~\ref{prop:lower} give~\eqref{eq:sandwich}.
By~\eqref{eq:apm} this is equivalent to
\[
 \left|L^2\bigl(2-M(D,g)\bigr)-cL-c(\log L+1-\log c)\right|\le\eta .
\]
This holds eventually for every fixed $\eta>0$, proving~\eqref{eq:main}.
\end{proof}

\section{Discussion}

The girth assumption enters the upper bound through the loss
$\log\alpha=O(g^{-2})$ in~\eqref{eq:loss}. When $g$ is of order
$\sqrt{\log D}$, this loss can be of the same order as the term
$2\eta/L$ in the final row estimate. It would be interesting to
determine whether the second term in~\eqref{eq:main} persists in that
regime. The lower bound already holds there. A separate question is
how few vertices suffice to realize the lower bound for prescribed
$D$ and $g$. The construction in Lemma~\ref{lem:cover} may double the
number of vertices for each shortest cycle processed at a stage.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}